\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage{microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\fi
\setlist{itemsep=2pt,topsep=4pt,parsep=1pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\1}{\mathbf 1}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\hypersetup{pdftitle={Uniform mixing controls interlaced correlations in Markov chains},pdfauthor={Obinna Okechukwu},
 pdfsubject={Probability theory. Uniform mixing controls interlaced correlations in Markov chains},pdfkeywords={Markov chains, uniform mixing, interlaced maximal correlation}}
\title{Uniform mixing controls interlaced correlations in Markov chains}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Uniform mixing controls the effect of a past event on the future across one cut. Bradley asked whether, for a Markov chain, this also forces small maximal correlation between two sets of observations that may alternate arbitrarily often. He proved the implication under a lower $\psi$ condition. We prove that every discrete-time Markov chain satisfies $\rho^*(k)\le2\sqrt{d(1-d)}$ for $d=\min\{2\phi(k),1/2\}$. The chain may be nonstationary and the state spaces arbitrary. The key is a conditional variance estimate that remains valid when the preceding observations change the input distribution of a transition. In a martingale decomposition each increment from the opposite set can then be paired with the next increment from the statistic's own set. The pairs are disjoint, so the bound is independent of the number of alternations. A stationary reset chain shows that the square-root order cannot be improved.
\end{abstract}
\noindent\textbf{Keywords.} Markov chains, uniform mixing, interlaced maximal correlation.

\smallskip
\noindent\textbf{2020 Mathematics Subject Classification.} Primary 60J05. Secondary 60E15, 60F17.

\section{A bound independent of the number of alternations}
A single gap separates past and future. If two sets of times interlace, many gaps may separate successive observations of different sets. Does uniform mixing across a single gap control their maximal correlation, independently of the number of gaps? Bradley posed this question for Markov chains \cite[p.~119, Question~5]{br}. We answer it affirmatively. The same argument works with a supremum over starting times and does not require a stationary law.

\begin{theorem}[Interlaced correlation]\label{markov}
Fix $k\ge1$. Let $(X_i)$ be any discrete-time Markov chain, possibly nonstationary. Let $\phi(k)$ be the supremum of $|\PP(B\mid A)-\PP(B)|$ for $A$ through a time $i$ of positive probability and $B$ from $i+k$ onward, over all cuts $i$. Let $\rho^*(k)$ be the supremum of absolute correlations of nonconstant square-integrable statistics on two sets of times at distance at least $k$ from each other. There is no constraint within a set. Then
\[
 \boxed{\quad \rho^*(k)\le 2\sqrt{d(1-d)},\qquad d=\min(2\phi(k),1/2).\quad}
\]
In particular $\phi$-mixing implies interlaced $\rho$-mixing for Markov chains.
\end{theorem}

In fact, as soon as $\phi(k)<1/4$ at one lag, the bound gives $\rho^*(k)<1$. Bradley \cite[Theorem~3.3(6)]{br} then gives exponential decay of $\rho^*$ for the chain.

Here and below the supremum over an empty collection of correlations is zero. Uniform mixing means $\phi(k)\to0$. Bradley's earlier theorem \cite[Theorem~1.2]{lower}, also stated in \cite[Theorem~3.3(7)]{br}, assumes a positive lower bound on $\PP(B\mid A)/\PP(B)$ at some lag, for positive-probability events. A bound on the absolute difference allows much more freedom on small events. Bradley \cite{br01} separated ordinary and interlaced maximal correlation even for stationary countable-state chains. The separation can persist under reversibility \cite[Theorem~1.1]{rev}. The proof uses the Markov property at each change of set. In the absence of the Markov property, the conditional transition estimate below need not apply to successive blocks. This is the distinction between Questions~5 and~2 of \cite{br}.

The common idea with the nonhomogeneous Markov chain CLT of Dobrushin \cite{dob} and its martingale proof by Sethuraman and Varadhan \cite{sv} is that a transition contracts even if its input distribution changes. In that line of work the observable is a sum of functions of individual states. Peligrad \cite[Proposition~13]{pe12} gives a two-sided variance bound for such sums using maximal correlation. Hafouta and Williams \cite[Theorems~2.1--2.3]{hw} study bounded additive observations under exponential uniform mixing. Our tests can be arbitrary functions of their entire sets of times. The point is to charge the variance revealed at an intervening block against a disjoint pair of forecast increments.

\section{Conditioning a transition}
A transition may have a very different input distribution after earlier observations have been revealed. The next estimate is the finite-state case of Sethuraman and Varadhan \cite[Lemma~5.1]{sv}. Their reverse-transition proof gives the short argument below. It is also the $\chi^2$ instance of the contraction comparison of Cohen et al.\ \cite{cohen}, via the identification with squared maximal correlation in \cite[Theorems~3.1--3.2]{rag}. Total variation here is the supremum of the difference over events.

\begin{lemma}[Finite channel]\label{finite}
For a finite transition matrix $K$ of total variation row diameter at most $d$, with \emph{any} input law, write $U,V$ for its input and output. Then
\[
 \Var(\E[f(V)\mid U])\le d\,\Var f(V).
 \tag{1}
\]
\end{lemma}

\begin{proof}
Drop null states. The adjoint $K^*$ in the two probability-weighted Euclidean spaces is reverse conditional expectation. It cannot increase the range width of a function. The forward matrix multiplies range width by at most $d$, by the definition of total variation. So every nonconstant eigenvector of $KK^*$ has eigenvalue at most $d$ in absolute value. The spectral theorem on the centered subspace proves (1).
\end{proof}

A finite partition of a Markov chain need not be Markov. We use finite partitions only to prove a conditional inequality for one transition.

\begin{lemma}[Conditional transition]\label{conditional}
Let $\mathcal H$ be a history and $U,V$ successive observations. Assume for each output event $E\in\sigma(V)$ that
\[
 \PP(E\mid\mathcal H,U)=\PP(E\mid U),\qquad
 |\PP(E\mid U)-\PP(E)|\le p\quad\text{a.s.}
\]
For $Z\in L^2(\mathcal H\vee\sigma(V))$,
\[
 \|\E(Z\mid\mathcal H,U)-\E(Z\mid\mathcal H)\|_2^2
 \le 2p\|Z-\E(Z\mid\mathcal H)\|_2^2 .
\]
\end{lemma}

\begin{proof}
Take finite partitions $(A_i)$ and $(B_j)$ in the input and output fields. Conditional expectations of $\1_{A_i\cap B_j}$ given $\mathcal H$ form a random probability table. For a union $E$ of output cells, its probability in a positive row is
\[
 \frac{\E[\1_{A_i}\PP(E\mid U)\mid\mathcal H]}{\PP(A_i\mid\mathcal H)}.
\]
Hence it differs from $\PP(E)$ by at most $p$. There are finitely many rows and unions, so the table has diameter at most $2p$ almost surely. Apply Lemma~\ref{finite} in this table with output values $c_j$ bounded and $\mathcal H$-measurable. Integrating proves the inequality for $Z=\sum c_j\1_{B_j}$ with the input replaced by its partition.

Such tests are dense by approximation on the algebra of finite unions of rectangles. For each input partition pass to arbitrary $Z$ by continuity of the projections. Finally the supremum of the left sides over finite input partitions gives the desired norm, since these subspaces are directed by refinement and their union is dense in $L^2(\mathcal H\vee\sigma(U))$. This avoids any assumption about regular conditional laws.
\end{proof}

\section{Pairing the increments}
\begin{proof}[Proof of Theorem~\ref{markov}]
It suffices to consider $2\phi(k)<1/2$, since otherwise the bound is one. Approximate each statistic in $L^2$ by functions of finitely many selected coordinates. In chronological order, group consecutive selected times belonging to the same set into a single vector. The vectors $Y_1,\ldots,Y_m$ form a Markov chain. Indeed the past of the selected vectors up to $Y_i$ is contained in the original history at the last time of $Y_i$ and contains that last state. A bounded function of the later vectors has conditional expectation given the original history measurable in this state. Projecting once more proves the claim. This also works when the transition law depends on time. Label the sets by squares and circles as in Figure~\ref{fig:pair}. The gap at each change is at least $k$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\foreach \i in {0,...,5} {
  \pgfmathtruncatemacro{\j}{\i+1}
  \node at (1.6*\i,0) {$Y_{\j}$};
}
\foreach \i in {0,2,4} {
 \draw (1.6*\i,0) circle(.37);
 \draw (1.6*\i+1.24,-.33) rectangle (1.6*\i+1.96,.33);
 \draw[->,thick] (1.6*\i,.46) to[bend left=32] (1.6*\i+1.6,.46);}
\foreach \i in {1,3} \draw[->] (1.6*\i,-.48) to[bend right=32] (1.6*\i+1.6,-.48);
\node[right] at (8.64,.62) {$F$};
\node[right] at (8.64,-.62) {$G$};
\end{tikzpicture}
\caption{For a statistic $F$ of the square blocks, the upper arrows pair each intervening circle with the next square. For $G$ the lower arrows use different pairs. The last square contributes nothing to $G$.}\label{fig:pair}
\end{figure}

Write $\mathcal F_i=\sigma(Y_1,\ldots,Y_i)$, with $\mathcal F_0$ trivial, and let $D_i$ denote the difference of successive conditional expectations. For a statistic $F$ of the squares and a circle at $i<m$, use Lemma~\ref{conditional} with $\mathcal H=\mathcal F_{i-1}$, $U=Y_i$, $V=Y_{i+1}$ and $p=\phi(k)$. The event definition implies the required bound by testing any exceptional set of inputs. In detail, for a fixed $E\in\sigma(Y_{i+1})$ a positive-probability event on which $\PP(E\mid Y_i)>\PP(E)+p$ would itself be an admissible past event contradicting the definition of $p$. The lower inequality follows by complementation. Only finitely many such null sets are removed at a time in the proof of Lemma~\ref{conditional}. The forecast $Z=\E(F\mid\mathcal F_{i+1})$ is measurable in $\mathcal H,V$. Indeed for a product of square functions the earlier factors are already known, and the conditional expectation of the later ones depends only on $V$ by the Markov property. Density gives the assertion for $F$.

The left side of the lemma is $\|D_iF\|_2^2$. The difference on the right is $D_iF+D_{i+1}F$. Orthogonality gives
\[
 \|D_iF\|_2^2\le d(\|D_iF\|_2^2+\|D_{i+1}F\|_2^2). \tag{2}
\]
A last circle contributes zero. The pairs are disjoint, so the fraction $x$ of the variance of $F$ revealed at circles is at most $d$. Similarly the fraction $y$ of the variance of a circle statistic $G$ revealed at squares is at most $d$. Normalize both variances to one. Only same-index increments contribute to the covariance. Cauchy--Schwarz on each set gives
\[
 |\Cov(F,G)|^2\le(\sqrt{(1-x)y}+\sqrt{x(1-y)})^2
 \le 2(x+y-2xy)\le4d(1-d).
\]
The last inequality uses monotonicity in both coordinates on $[0,1/2]^2$.
\end{proof}

\section{Sharpness and an application}
A long run without a reset carries information from a rare initial state. Weighting large initial states can make this information visible on the square-root scale.

Consider the stationary chain of ages on $\{0,1,\ldots\}$, incrementing by one with probability $p\in(0,1)$ and resetting to zero otherwise. Its marginal is $\pi(j)=(1-p)p^j$. Coupling the resets gives $\phi(k)\le p^k$. Run a chain from a past-conditioned initial distribution and one from $\pi$ with the same future reset decisions. The complete paths from time $k$ agree if there has been even one reset by then. Conditioning on initial age $j$ and testing for age $j+k$ at time $k$, then sending $j\to\infty$, gives equality. In fact
\[
 \rho^*(k)\ge \frac{2\sqrt{\phi(k)}}{1+\phi(k)} .
\]
To see this, set $f_L(j)=p^{-j/2}\1_{\{j<L\}}$. The mean is bounded independently of $L$ and the variance is $(1-p)L+O(1)$. The covariance at any fixed lag $h$ is $(1-p)(L-h)p^{h/2}+O(1)$ as $L\to\infty$ by separating paths with no reset. The contribution of the other paths to the product expectation stays bounded since the final age on these paths depends only on the independent reset choices. Take the two sums of $f_L$ on the odd and even multiples of $k$ among the first $2m$ positive multiples. As $L\to\infty$ their correlation tends to that obtained from unit variances and correlations $q^{|i-j|}$ at multiples $ik,jk$, where $q=p^{k/2}$. Sending $m\to\infty$ gives
$2\sum_{j\ge0}q^{2j+1}/(1+2\sum_{j\ge1}q^{2j})=2q/(1+q^2)$
by summing over the distances. Thus the square-root order is optimal. We do not assert an optimal universal constant. The interlaced estimate in this example is of order $2p^{k/2}$ as a lower bound, whereas Theorem~\ref{markov} gives $(2\sqrt2+o(1))p^{k/2}$ as $k\to\infty$.

For a stationary chain the bound also prevents cancellation between many separated blocks. We include the argument to show why a single lag with $\rho^*(k)<1$ suffices.

\begin{corollary}
Let $Z_i$ be a centered square-integrable function of the state of a stationary $\phi$-mixing chain, with $\sigma_n=\|\sum_{i=1}^n Z_i\|_2\to\infty$. Then $\liminf_n\sigma_n^2/n>0$.
\end{corollary}

\begin{proof}
Choose $k$ with $r=\rho^*(k)<1$ by the theorem. The bound passes to functions of the state. Put $D=(1+r)/(1-r)$. If $T_i$ are sums on finite index blocks at mutual distance at least $k$, then
\[
 D^{-1}\sum_i\|T_i\|_2^2\le\left\|\sum_i T_i\right\|_2^2
 \le D\sum_i\|T_i\|_2^2 .
\]
Indeed, choose signs and let $U,V$ be the totals of the positive and negative groups before applying signs. For $H=\|U\|_2^2+\|V\|_2^2$, both $\|U+V\|_2^2$ and $\|U-V\|_2^2$ lie in $[(1-r)H,(1+r)H]$, since $2|\E UV|\le rH$. This includes empty groups or zero variances. Compare the two quantities by a factor $D$, then average over independent fair signs to remove all cross terms from the signed square.

Fix $l\ge k$ so large that $\sigma_l>D\sigma_k$. In $1,\ldots,n$ take $m=\fl{n/(l+k)}$ successive pairs of blocks of lengths $l,k$. The long blocks are mutually separated, as are the short blocks. Apply the lower bound to the long ones, the upper bound to the short ones, and the triangle inequality to the remaining fewer than $l+k$ terms. This gives
\[
 \sigma_n\ge \sqrt m\left(D^{-1/2}\sigma_l-D^{1/2}\sigma_k\right)
       -(l+k)\|Z_0\|_2 .
\]
The coefficient of $\sqrt m$ is positive.
\end{proof}
Consequently Peligrad's invariance principle \cite{pe85} applies to the partial sums at divisor $\sigma_n$.

The last proof uses the Markov property only to produce a lag with $\rho^*(k)<1$. The implication for the CLT was already noted in Bradley's discussion of Question~2 \cite[p.~114]{br}. The variance comparison also follows for separated Markov blocks by applying \cite[Proposition~13]{pe12} to their vector chain. The sign argument applies to general sequences. Thus any centered stationary square-integrable uniformly mixing sequence with $\sigma_n\to\infty$ for which the standard central limit theorem fails must satisfy $\rho^*(k)=1$ at every lag.

\end{document}